\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\title{Universal Bloch--Kato norms in a uniformizer Kummer tower}
\author{}\date{}
\begin{document}\maketitle
\begin{abstract}
We compute geometric Bloch--Kato universal norms of semistable
representations over the tower of compatible $p$-power roots of
a uniformizer, with arbitrary Hodge--Tate weights and nonzero
monodromy. Frobenius boundary values yield Laurent functions
with specified poles, zeros and residues. Monodromy saturation,
a determinant estimate and a differential argument force the
required vanishing and give an integral isomorphism.
\end{abstract}

\section{Statement and reduction}
Let $K/\Q_p$ be finite, with maximal unramified subfield $K_0$,
absolute ramification index $e$, and valuation $v(p)=1$.
Fix a uniformizer $\pi$ and roots $\pi_0=\pi$,
$\pi_{n+1}^p=\pi_n$; set $K_n=K(\pi_n)$ and $L=\bigcup K_n$.
The weight of $\Q_p(1)$ is $1$. For de Rham $W$ and a
stable lattice $T$, put $A=W/T$. Write $W^-$ for the largest
quotient with weights at most zero, and $A^-$ for its quotient
by the image of $T$. The exponential condition $H_e^1(L,A)$
is the direct limit of the finite-layer images of rational
exponential conditions in discrete cohomology.

\begin{theorem}\label{main}
If $W$ is semistable over $K$, or becomes semistable over a
finite tame extension of some $K_n$, then
\[
 0\longrightarrow H_e^1(L,A)\longrightarrow H^1(L,A)
   \longrightarrow H^1(L,A^-)\longrightarrow0 .
\]
Equivalently, for $S=T^\vee(1)$ and $P$ the intersection of
$S$ with the largest positive-weight subrepresentation,
\[
 \varprojlim_{n,\mathrm{cor}} H^1(K_n,P)
 \ \xrightarrow{\sim}\ 
 \varprojlim_{n,\mathrm{cor}}H_g^1(K_n,S).
\]
The lattice condition is the inverse image of the rational
geometric condition. No bound on the weights or dimension is imposed.
\end{theorem}

The Eisenstein bases over $K_0$ show that Frobenius modulo $p$
is surjective at the union and the valuation nondiscrete.
Thus the completion is perfectoid and
$\operatorname{cd}_p G_L\le1$ \cite[Proposition 3.4.1]{Pon}.
For now assume semistability over $K$. It suffices to prove
$H_e^1(L,A)=H^1(L,A)$ under
\begin{equation}
 h=\max\operatorname{HT}(W)\ge1,\qquad
 \text{every nonzero quotient of }W\text{ has weight }h .
 \label{h}
\end{equation}
Indeed when $W^-=0$, take the maximal quotient with weights
strictly below $h$. Its kernel satisfies \eqref{h}, by
maximality, and the quotient has no nonpositive quotient.
Apply induction on dimension and lift the exponential
condition on the quotient using surjectivity on tangent
spaces and naturality of the exponential. For general $W$, the
kernel of $W\to W^-$ has no nonpositive quotient (push out
to a larger quotient otherwise); the dimension bound and
$H_e^1(L,A^-)=0$ give the claim.

Assume \eqref{h} and choose $\chi:H^1(L,A)\to\Q_p/\Z_p$
annihilating the exponential condition. For $b\in H^1(L,W)$ the
compatible residues $p^r\chi(\overline{p^{-r}b})$ modulo
$p^r\Z_p$ define $\eta(b)\in\Q_p$. This is linear and continuous
on cocycles: its value on a $p^jT$-valued cocycle is divisible
by $p^j$. Let $\widehat t_W$ be the image of
$B_{\rm dR}^+\otimes_KD_{\rm dR}(W)$ in
$(B_{\rm dR}/B_{\rm dR}^+)\otimes W$. Pull back the exponential
period sequence along this image, with connecting homomorphism
$\delta$. The functional $\lambda=\eta\delta$ on
$\widehat t_W^{G_L}$ is continuous by open mapping in the
Banach realization of the sequence (and the uniform estimate
on difference cocycles). It kills $t_W(L)$, since these
algebraic tangent values and their rational multiples give
finite-layer exponential classes. By Ponsinet's
Corollary 3.4.5(i) \cite{Pon}, the pulled-back period module
modulo $T$ has vanishing first cohomology under \eqref{h},
since the kernel of the maximal nonpositive quotient is
all of $W$. Thus the discrete connecting map is onto and
$\lambda=0$ implies $\chi=0$.

\section{Frobenius boundary values}
Put $X=[\pi^\flat]$ and let $E$ be the Eisenstein polynomial
of $\pi$ over $K_0$. In the completed local ring at the
untilt point take $u=\log(X/\pi)$ as parameter. Put
$D=D_{\rm st}(W)$, $F(d)=B\sigma(d)$, with $\sigma$ the
arithmetic Frobenius of $K_0$. For the logarithmic
semistable period $\ell$, $\varphi\ell=p\ell$,
$c_N=N_B(\ell)\ne0$ and its de Rham value is $u+b$
for a constant $b\in K$ \cite[Sections 9.1--9.3]{BC}.
Put $N=-N_D/c_N$. The map
\[
 J(d)=\operatorname{comp}_{\rm st}(e^{\ell N}d)
   \in B_{\rm cris}\otimes W,\qquad \varphi J(d)=J(Fd)
\]
has values in $G_L$-invariants. Monodromy cancels and
$N_DF=pFN_D$ gives the Frobenius relation. Transport the
de Rham coordinates by $e^{bN}$ and the filtration by its
inverse; the local comparison is now $e^{uN}$. This
transport preserves filtered degrees of $N$-stable
subspaces and their quotients.

On the absolute Fargues--Fontaine space use radii
$|X|_s=p^{-s}$, $|p|=p^{-1}$. With $1/(ep)<c<1/e$
rational put $I=[c,pc]$ and denote the corresponding
algebras by $\mathcal B_I,\mathcal B_c$. Frobenius pulls
the $ps$ boundary back to $s$. The untilt orbit meets $I$
exactly once. We use the curve's annulus gluing description,
completed local ring $B_{\rm dR}^+$ at the untilt point,
and the zero orbit of the crystalline period $t$
\cite{FS,SW}. Elements of $B_e=B_{\rm cris}^{\varphi=1}$
and the components of $J$ are meromorphic there with poles
only along this orbit. Indeed a common power of $t$ puts the
finitely many components in $B_{\rm cris}^+$. On $s\ge1/e$
the primitive element $[p^\flat]-p$ has norm at most
$p^{-1}$, so the divided powers are bounded and the
$p$-adically completed divided-power algebra evaluates there.
The invertible Frobenius relation extends to all radii,
and division by $t$ gives the assertion.

There is a norm-controlled exact sequence
\begin{equation}
0\to\Q_p\to\mathcal B_I\overset{d}{\longrightarrow}\mathcal B_c\to0,
\qquad dy=y|_c-\varphi(y|_{pc}).
\label{ann}
\end{equation}
The kernel is the global regular functions on the curve.
For a Teichmuller term $[x]$, solve $y-y^p=x$ in the tilt
of $\mathbb C_p$. Choose the small solution when $|x|<1$,
and otherwise use $|y|=|x|^{1/p}$. Then $\|[y]\|_I\le
\|[x]\|_c$, and $[y]-[y^p]-[x]\in p[x]W(\mathcal O_{C^\flat})$
because it is integral after dividing by $[x]$ and vanishes
modulo $p$. Use this for finite Witt expansions (also with
powers of $p$), then approximate and iterate on the error,
which has norm decreased by $p^{-1}$. This proves
surjectivity with no norm loss. For invariant $b_0$ in the
target tensor $W$, lift to $y$ and put
$\nu(b_0)=-\eta([g\mapsto gy-y])$. The kernel of \eqref{ann}
makes this well-defined, and the norm bound makes it bounded.

For $0\le r<1$ in $\Z[1/p]$ and
$g(T)\in K_0[T,T^{-1},1/E(T)]\otimes D$ let
$f=X^r J(g(X))$, applying $J$ to the columns. If its
principal part lies in $\widehat t_W$, then
\begin{equation}
\nu(df)=\lambda([X^r e^{uN}g(\pi e^u)]).
\label{test}
\end{equation}
Lift $df$ to a regular $y$ on $I$, and the given principal
part to $w\in B_e\otimes W$ by the fundamental sequence.
Then $f-y-w$ glues and is regular also at the untilt point,
hence belongs to $W$. The difference cocycles of $w$ and
$y$ give opposite classes, proving \eqref{test}.

\section{Laurent interpolation and local residues}
On row vectors set $\Psi l=\sigma(l)B^{-1}$, $\tau=\Psi^{-1}$.
Define $a(x)$ for $x\in\Z[1/p]$ by trace duality:
\[
 \Tr_{K_0/\Q_p}(a(x)d)=\nu(X^x J(d)|_c),\qquad
 b(x)=a(x)-\tau a(px).
\]
We have $\|a(x)\|\ll p^{-cx}$; the row $b(x)$ represents the
boundary difference of $X^xJ(d)$. For $r$ as in
\eqref{test}, apply it to $g(T)=T^j E(T)^hd$. The principal
part vanishes for every $j\in\Z$, so $b(r+j)$ obeys the
bilateral recurrence $E^h$. Its solutions are finite sums
$\sum_\iota\iota(\pi)^j P_{r,\iota}(j)$ over embeddings over
$K_0$, with polynomials of degree below $h$. The first
$eh$ terms bound their coefficients uniformly in $r$,
hence $\|b(x)\|\ll p^{-x/e}$. In the positive direction
use $a(x)=b(x)+\tau a(px)$ and $pc>1/e$; in the negative
direction use $a(x)=\Psi(a(x/p)-b(x/p))$ and $c<1/e$.
This yields $\|a(x)\|\ll p^{-x/e}$ for $x\ge0$ and
$\|a(x)\|\ll p^{-x/(ep)}$ for $x<0$.

For $q=p^m$ define the usual Laurent series in $z$
\[
 Y_m(z)=\sum_{n\in\Z}\Psi^m a(n/q)z^{-n}
 \quad\left(\frac1{epq}<v(z)<\frac1{eq}\right).
\]
With $s_m=c/p^m$ we have $\|\tau^mY_m\|_{s_m}\ll1$.
For $m\ge1$, the coefficient differences of $Y_m$ and
$Y_{m-1}$ are $\Psi^m b(n/q)$. Splitting $n$ by its
residue modulo $q$ and applying the recurrence, their
sum for $n>0$ is the outer expansion of a rational function
$R_m$ with poles of order at most $h$ at
$(\sigma^mE)(z^q)=0$. The sum for $n\le0$ is the negative
inner expansion of the same function; this follows from
the geometric series and its logarithmic derivatives,
including the constant term. On an annulus across the
boundary, add $R_m$ to the $n>0$ part of $Y_{m-1}$ and
the $n\le0$ part of $Y_m$. The result agrees with both
and defines a single meromorphic row $Z$.

Let $d_i$ be a filtration-adapted basis of $D_K$ with
weights $h_i$ (the filtration jumps are $-h_i$).
At a root $\alpha$ of $(\sigma^mE)(z^q)$ write
$\alpha^q=\iota(\pi)$, $\iota|_{K_0}=\sigma^m$,
and $s=q\log(z/\alpha)$, and put
$B_m=B\sigma(B)\cdots\sigma^{m-1}(B)$. We claim
\begin{equation}
 Z B_m e^{-s\iota(N)}\iota(d_i)
       \in s^{-h_i}\overline K[[s]],\qquad
 [s^{-1}]Z B_m e^{-s\iota(N)}=0 .
 \label{local}
\end{equation}
In particular negative weights require actual zeros.

For a residue class $j$ modulo $q$, apply its rotation
projector at level $m$, remove $z^{-j}$ and apply $\tau^m$
to coefficients. The resulting row $U_r(T)$ with $T=z^q$,
$r=j/q$, has outside and inside coefficients
$a(l+r)$ and $\tau a(p(l+r))$ respectively at $T^{-l}$.
For any $g$ of \eqref{test}, the difference of the constant
terms of $U_rg$ on the two boundaries is the sum of residues
of $U_rg\,dT/T$, by subtracting the principal parts of the
finitely many poles. The two expansions and trace pairing
give exactly
\[
 \Tr_{K/\Q_p}\Res_{s=0}U_r(\pi e^s)g(\pi e^s)\,ds
         =\nu(d(X^rJ(g(X)))) .
\]
Other roots are accounted for by the relative trace; no
Laurent expansion is evaluated outside its annulus.
The local Laurent coefficients of $g(\pi e^s)$ can be
specified over $K$ to arbitrary finite precision with any
fixed lower bound: separability gives
$K_0[T]/(E^b)\simeq K[[s]]/(s^b)$ and dividing by powers of
$E$ gives the principal parts. Test $e^{sN}g(\pi e^s)$
approximating $s^{h_i+l}a d_i$ for all $l\ge0$, $a\in K$,
to sufficient precision. This is in the zero-part lattice
of the tangent quotient, since $\Fil^0$ there has basis
$s^{h_i}d_i$ and $X^r$ is a unit. Hence the right side is
zero. Nondegeneracy of trace gives the first local bound
for $U_re^{-sN}d_i$. For the residue itself, choose
$e^{sN}g(\pi e^s)$ approximating $e^{-rs}d$ for any
$d\in D_K$. After multiplying by $X^r$ this gives the
algebraic tangent value $\pi^r d$, killed by $\lambda$.
Thus $[s^{-1}]e^{-rs}U_re^{-sN}=0$. To transfer back,
$z^{-j}=\alpha^{-j}e^{-rs}$ and
$\Psi^m l=\sigma^m(l)B_m^{-1}$. Together these give
\eqref{local}.

\section{Saturation by monodromy}
Write $M(l)=lN$ on the row space, so $M\Psi=p\Psi M$.
For a weight vector $a=(a_i)$ define the lattice
\[
 \mathcal J_a=\{l:\ l e^{-sN}d_i\in s^{-a_i}K[[s]]
                                      \text{ for every }i\}.
\]
For a $\Psi$-stable $K_0$-space $U$ write $d_a(U)$ for the
negative valuation of the determinant of the intersected
lattice in $U_K((s))$, and $t_N(U)$ for the valuation of
the determinant of Frobenius on $U$. Degrees are additive
in a strict sequence of lattices, and $t_N$ is additive.
Let $a=H$ be the original weights and let $H'$ replace
only the maximal weight $h$ by $h-1$.

\begin{lemma}\label{wa}
Every nonzero $\Psi$-stable $U$ satisfies
$d_H(U)\le t_N(U)$ and $d_{H'}(U)<t_N(U)$.
\end{lemma}
\begin{proof}
For an $M$-stable subspace, $e^{-sN}$ preserves it and
has determinant one. Thus the degree for $H$ is the
induced dual Hodge number, and the weak admissibility
inequality applies. If equality holds, the subobject is
weakly admissible and so comes from a nonzero quotient
of $W$ by the Colmez--Fontaine equivalence \cite{CF}.
It has the weight in \eqref{h} (the corresponding dual
filtration jump for the row lattice), so passing to $H'$
strictly lowers its lattice degree.

For arbitrary $U$, set $\Delta(V)=d_a(V)-t_N(V)$,
fixing $a=H$ or $H'$. If a counterexample exists, choose
a nonzero stable subspace $U_0$ of it on which $\Delta$
is maximal. The integers are bounded by fixed lattice
bounds and the operator norms of $\Psi$ and its inverse.
Let $U_j=\sum_{i=0}^j M^iU_0$, $V_j=U_j/U_{j-1}$, and
let $C_j$ be the kernel of $M^j:U_0\to V_j$. All spaces
in these comparisons are $\Psi$-stable.
The induced lattice on $U_0/C_j$ has degree at least its
Newton number by maximality of $\Delta(U_0)$.
The operator $\nabla=\partial_s-M$ satisfies
$(\nabla l)e^{-sN}=\partial_s(le^{-sN})$, so
$s^j\nabla^j\mathcal J_a\subset\mathcal J_a$.
Modulo $U_{j-1}$ the only term on the initial lattice
is $(-s)^j M^j$. Writing $r_j=\dim V_j$,
\[
 d_a(U_j)-d_a(U_{j-1})
 \ge d_a(U_0)-d_a(C_j)-jr_j
 \ge t_N(U_0/C_j)-jr_j=t_N(V_j).
\]
The last equality uses $\Psi M^j=p^{-j}M^j\Psi$.
The final $M$-stable saturation therefore has $\Delta$
at least $\Delta(U_0)$, contradicting the stable case.
\end{proof}

\section{Determinants and the differential argument}
Write $\mathcal R$ for the Robba ring in $z$ over $K_0$,
$\mathcal M$ for its fraction field, and $\mathcal E^\dagger$
for the bounded Robba field. For a bounded nonzero series,
discreteness of coefficient valuations and convergence on
the negative side give a lowest index of maximal coefficient
norm; sufficiently near the outer boundary that monomial
dominates, giving an inverse. The field is stable under
$\partial=z\,d/dz$, with constants $K_0$.
Consider rows $Y$ obeying the first part of \eqref{local}
with weights $a$, for all sufficiently large levels, with
no other poles near the outer boundary, and
$\|\tau^mY\|_{s_m}=O(1)$. The shift
$\mathcal F Y=\Psi(Y(z^p))$ preserves these conditions,
and also preserves the residue condition when it holds:
at level $m$ the local variable for $z^p$ at level $m-1$
is the same, and $B_m=B\sigma(B_{m-1})$ gives the needed
transport. The norm uses $p s_m=s_{m-1}$.
All these rows belong to $\mathcal M$, by multiplying by
a fixed power of the product below to clear poles.

\begin{lemma}\label{det}
For $a=H'$ such a row is zero. For $a=H$ its shifts span
a finite-dimensional space over $\mathcal E^\dagger$.
\end{lemma}
\begin{proof}
If $Y\ne0$, the span $U(z)$ of its shifts over $\mathcal M$
is invariant under the shift: going forward one index does
not change dimension since each nonzero minor stays nonzero
under Frobenius substitution. Hence
$U(z)=\sigma(U(z^p))B^{-1}$. Iteration makes the space
invariant under rotation by all roots of $p$-power order.
For detail, put any Plucker-coordinate ratio on a fixed outer
annulus as a quotient of Robba series. For each rotation
invariance holds initially as a germ, hence on this fixed
annulus by clearing denominators and analytic uniqueness.
Choose a small common radial subannulus, where the denominator
has a dominant monomial (avoid the finitely many ties on a
compact interval). Its Newton polygon radii are unchanged
by rotation; one Laurent expansion there is invariant under
all such rotations. Only the constant coefficient survives.
Thus $U(z)$ is the scalar extension of a constant
$\Psi$-stable space $U$.

Take a basis of shifts and let $b(z)$ read its exterior
product in a constant volume basis of $U$. At level $m$,
$UB_m=\sigma^m U$; intersecting the local lattice on this
space bounds its poles by $d=d_a(U)$, or forces zeros of
order at least $-d$ if $d<0$. The determinant of $\tau^m$
has norm $p^{m t_N(U)}$, giving $\|b\|_{s_m}\ll p^{-m t_N(U)}$.
For a sufficiently large fixed $m_0$ set
\[
 P_0(z)=\prod_{i\ge m_0}
    \frac{(\sigma^i E)(z^{p^i})}{\sigma^i(E(0))}.
\]
The product converges on closed subdiscs and has simple
zeros at exactly the indicated levels. The Eisenstein bounds
give norm $p^{1-e p^i s_m}$ at $s_m$ when $i\le m$ and norm
one otherwise. Hence $\|P_0\|_{s_m}=p^{m+O(1)}$. The function
$bP_0^d$ is analytic on an outer annulus, also for negative $d$
by the prescribed zeros, and
\[
 \|bP_0^d\|_{s_m}\ll p^{m(d-t_N(U))}.
\]
A strict negative exponent forces each Laurent coefficient
to vanish. Lemma~\ref{wa} thus proves the assertion for
$H'$. For $H$ the exponent is necessarily zero, and the
same argument gives boundedness for every such exterior
product (between radii use log convexity of the norms).
Cramer's rule expresses all shifts over the chosen basis
with coefficients ratios of these bounded functions.
\end{proof}

For $k\ge0$ apply to $Z$ the rotation average over
$\mu_{p^k}$ minus that over $\mu_{p^{k+1}}$, and call the
result $Y$. It is defined over $K_0$ and satisfies both
conditions of \eqref{local} at every $m>k$: rotations permute
roots over the same embedding and do not change their
local log coordinate. The norm bound is unchanged up to
a constant depending on the fixed $k$. Its Laurent
support consists of exponents with $p$-adic valuation $k$.
If $h=1$, the residue condition lowers the maximal pole
and Lemma~\ref{det} gives $Y=0$. Suppose $h\ge2$, put
$Y_i=\mathcal F^iY$, and take finitely many
$f_i\in\mathcal E^\dagger$. We show that
\begin{equation}
 \sum_i(\partial^j f_i)Y_i=0\quad(0\le j\le h-2)
      \quad\Longrightarrow\quad \sum_i(\partial^{h-1}f_i)Y_i=0 .
 \label{raise}
\end{equation}
At a sufficiently high root write the locally transformed
$Y_i$ as $\sum_{\ell\ge-h}y_{i,\ell}s^\ell$ and
$g_i(s)=f_i(\alpha e^{s/p^m})$. Then $y_{i,-1}=0$
and $\partial=p^m d/ds$ locally. The row polynomial
\[
 Q(T)=\sum_{b=0}^{h-1}\frac{T^b}{b!}
                      \sum_i y_{i,-1-b}g_i^{(b)}(0)
\]
has $Q(0)=0$. Taking the coefficient of $s^{-1-j}$ in
the $j$th relation gives $Q^{(j)}(1)=0$ for all
$0\le j\le h-2$. Therefore $Q=0$, and its top coefficient
shows cancellation of the order-$h$ pole in the last sum
of \eqref{raise}. Analytic scalar multiplication and
addition preserve the bound on every other component
(including zeros for negative weights); $\partial$
preserves boundedness of coefficients. Lemma~\ref{det}
with $H'$ proves \eqref{raise}.

By the product rule the first relations in \eqref{raise}
are equivalent to $\sum_i f_i\partial^jY_i=0$ for the
same range of $j$: differentiating the lower mixed
relations relates consecutive mixed terms at each total
degree. Lemma~\ref{det} gives finite-dimensionality over
$\mathcal E^\dagger$ for the space of all $Y_i$ and their
derivatives through degree $h-2$ (differentiate a fixed
finite basis and its coefficients). Enough shifts
therefore yield a nonzero relation vector. By
\eqref{raise} its solution space is stable under componentwise
differentiation. Normalize one coefficient of a minimum-support
nonzero solution to one. Differentiation would give a smaller
support unless the solution were constant. But distinct
$Y_i$ have Laurent supports of $p$-adic valuations $k+i$,
disjoint on any common pole-free annulus. Hence a nonzero
constant relation is impossible unless $Y=0$.
This is the differential-algebra step in the method of
Berger \cite{Ber}; here its hypothesis is obtained from
the Kummer residue calculation.

Every such rotation difference of $Z$ is now zero, initially
as an outer germ, hence on the original annulus by analytic
uniqueness. This makes every nonzero-index Laurent coefficient
vanish in each $Y_m$, so $a(x)=0$ and $b(x)=0$ when $x\ne0$.
The bilateral recurrence has nonzero constant term and implies
$b(0)=0$ as well. Formula \eqref{test} shows that
$\lambda$ kills all the test values with polynomial $g$.
Finite jet interpolation as above shows, in particular, that
$\lambda$ kills every $[X^r u^l a d_i]$ with $a\in K$,
$h_i>0$, $0\le l<h_i$, and $0\le r<1$ in $\Z[1/p]$.

These values span a dense subspace of the invariant tangent
space. Indeed each positive component is
$B_{\rm dR}^+/u^{h_i}$. At level zero Ax--Sen--Tate identifies
the invariants with $\widehat L$. The $\pi^r$ give an
orthogonal $K$-basis on each finite layer (their valuations
are distinct modulo $v(K^\times)$) and hence an orthogonal
basis of the completion. The $X^r$ are uniformly bounded in
each fixed period quotient, as images of Teichmuller elements
of $A_{\rm inf}$; the corresponding convergent series therefore
lift the degree-zero invariant coefficient. Subtract and
divide by the invariant $u$ to lift the next coefficient;
iterate at most $h_i$ times. This argument uses the test
functions, not density of $L$ itself in a higher period
quotient. Continuity gives $\lambda=0$. By the initial
reduction this proves exactness. At finite levels local
Tate duality identifies the annihilator of the discrete
exponential local condition with the geometric lattice
condition, and restriction is adjoint to corestriction.
Pontryagin duality proves the integral statement.

\section{Tame descent and scope}
Replacing $K$ by $K_n$ does not change the tower.
Largest positive subrepresentations and nonpositive
quotients commute with restriction to finite extensions:
pass to the normal closure and use invariance of the weights
and uniqueness of the largest subrepresentation or quotient.
A finite tame extension of $K_n$ is contained in
$F=K'(\rho)$, with $K'/K_n$ finite unramified and
$\rho^d=\pi_n$, $d$ prime to $p$; this is the standard
tame description by Hensel's lemma after adjoining the
residue units and roots of unity unramifiedly. For
$a p^r+b d=1$ the elements $\rho^a\pi_{n+r}^{b}$ give
compatible $p^r$th roots of $\rho$ in $FL$, with $d$th
power $\pi_{n+r}$. Thus $FL$ is a uniformizer tower over
$F$. If $W^-=0$, apply the result there. Restriction followed
by corestriction multiplies by $[FL:L]$, and
$H^1(L,A)$ is $p$-divisible because
$H^2(L,A[p])=0$. The exponential condition is preserved
by corestriction, so equality descends to $L$, even if the
unramified degree had a $p$-part. Use the same reduction
to the kernel of $W\to W^-$ for general $W$.

Ponsinet's perfectoid result \cite[Theorem 3.5.3]{Pon}
already proves the discrete formula for weights at most
one. His higher-weight criterion \cite{Pon2} assumes period
density, which can fail in this uniformizer tower. The
argument above is confined to this tower and the stated
semistability assumption. It does not give an integral
formula for an arbitrary perfectoid tower: in a cyclotomic
tower, for instance, $S=\Z_p(-1)$ has zero positive part
but the torsion inflation classes from
$S/(\gamma^{p^n}-1)S$ form a nonzero geometric norm system.
Corestriction on these cyclic quotients is the natural
projection, so this phenomenon is integral.

\paragraph{The maximal abelian subextension.}
This is a separate local-field observation. Put
$C_{\rm cyc}=K(\mu_{p^\infty})$. The normal closure $LC_{\rm cyc}$
has Galois group embedded into
$\Z_p\rtimes\Z_p^\times$ via the Kummer cocycle of $\pi$
and the cyclotomic character. The translation subgroup
is nonzero: otherwise the cocycle would factor through the
abelian cyclotomic group and would be a rational coboundary.
Indeed commuting with an element with cyclotomic value
different from one makes every value of the cocycle a fixed
multiple of the character minus one. This contradicts the
nonzero valuation of the Kummer class under the Kummer
isomorphism. The translation subgroup is thus open in
$\Z_p$, and commutating it with an element of cyclotomic
value different from one yields an open translation subgroup
in the commutator. The subgroup fixing $L$ has zero
translation coordinates. Its projection to the cyclotomic
group is open: elements in an open neighborhood of the
identity with translation in the available translation
subgroup can be corrected by translations. Therefore the
subgroup generated by the subgroup fixing $L$ and the
commutator is open in the whole Galois group. Its fixed field,
the maximal abelian subextension of $L/K$, is finite.

\paragraph{Two filtered-module checks.}
Over $\Q_p$, choose weights $-m,m+1$ with $m\ge1$, and
$F d_1=d_2$, $F d_2=p^{-1}d_1$, $N_D=0$.
Any intermediate filtration line gives total Hodge and Newton
numbers $-1$; there is no proper Frobenius-stable line since
$X^2-p^{-1}$ is irreducible by valuation. For a noncrystalline
check take $Fd_1=p^{-1}d_1$, $Fd_2=d_2$,
$N_Dd_2=d_1$, with intermediate filtration line $\Q_p d_2$.
Again both totals are $-1$. The unique proper nonzero
$(F,N_D)$-stable line $\Q_p d_1$ has Hodge number
$-(m+1)<-1$, so weak admissibility holds. Both modules
give irreducible semistable representations by
Colmez--Fontaine; the second has genuine monodromy.
Both have no nonpositive quotient and their dual twists
have the same pair of weights, so the geometric universal
norms are zero in each of these integral examples.

\noindent AI assistance was used.
\end{document}